\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The secant hypersurface of P1 x P1 embedded by O(3,6) has degree 28 and multiplicity 25 along the surface},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\ahat}{\widehat{\alpha}}

\title{The secant hypersurface of $\PP^1\times\PP^1$ embedded by $\cO(3,6)$\\ has degree $28$ and multiplicity $25$ along the surface}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $X$ be $\PP^1\times\PP^1$ embedded in $\PP^{27}$ by $\cO(3,6)$, whose secant variety $\sigma_9(X)$ is a hypersurface. When a nonzero form of degree $R$, the generic rank (the least $r$ with $\sigma_r(X)=\PP^{27}$), vanishes on $\sigma_{R-1}(X)$, the Waldschmidt constant is $R/(R-1)$; here $R=10$ and no such form exists. We prove that $\sigma_9(X)$ has degree $28$ and that its equation has multiplicity $25$ at a general point of $X$. Hence the Waldschmidt constant of $X$ (the limit of $\alpha(m)/m$, where $\alpha(m)$ is the least degree of a nonzero form vanishing to order $m$ along $X$) is $28/25$, and for every $n\ge1$ the largest multiplicity along $X$ of a nonzero form of degree $n$ is $\lfloor(8n+\lfloor n/28\rfloor)/9\rfloor$. The degree is certified by an exact modular computation with two $37\times37$ matrices of linear forms. We also compute the Waldschmidt constant of $\PP^2\times\PP^{m-1}$ embedded by $\cO(1,2)$ for every $m\ge2$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $X\subsetneq\PP^{N-1}$ be an irreducible nondegenerate projective variety over $\C$, other than $\PP^{N-1}$ itself, and $\widehat X\subset\C^N$ its affine cone. For a form $F$ and a point $x\in\widehat X$, $x\ne0$, let $\ord_xF$ be the multiplicity of $F$ at $x$ (the least $j$ such that some partial derivative of order $j$ of $F$ does not vanish at $x$; $\ord_x0=+\infty$), and let $\ord_XF=\min_{x\in\widehat X\setminus0}\ord_xF$, which is the multiplicity of $F$ at a general point of $X$. By the theorem of Zariski and Nagata (as recalled in~\cite[p.~3]{CLPS}), the forms with $\ord_XF\ge m$ are the forms of the $m$-th symbolic power $I_X^{(m)}$ of the ideal $I_X$ of forms vanishing on $X$. Let
\begin{align*}
\alpha(m)&=\min\{\deg F:\ F\ne0,\ \ord_XF\ge m\},\\
D(n)&=\max\{m:\ \ord_XF\ge m\ \text{for some nonzero form $F$ of degree $n$}\},
\end{align*}
so $\alpha(m)$ is the initial degree of $I_X^{(m)}$ and $D(n)=\max\{m:\alpha(m)\le n\}$. Products add degrees and orders, so $\alpha$ is subadditive and the Waldschmidt constant $\ahat(X)=\lim_{m\to\infty}\alpha(m)/m$ exists; then $\lim_{n\to\infty}D(n)/n=1/\ahat(X)$. Let $\sigma_r(X)$ be the $r$-th secant variety (the closure of the union of the linear spans of $r$ points of $X$), and let the generic rank $R$ be the least $r$ with $\sigma_r(X)=\PP^{N-1}$; $R\ge2$ since $\sigma_1(X)=X$.

\paragraph{Why this case.} Waldschmidt constants are known for several classical varieties; for example, Kumar and Mukundan~\cite{KM} compute them for the ideals of minors of generic, generic symmetric and Hankel matrices. The simplest situation is that some nonzero form of degree $R$ vanishes on $\sigma_{R-1}(X)$: then $D(n)=\lfloor(R-1)n/R\rfloor$ for every $n$ and $\ahat(X)=R/(R-1)$ (Remark~\ref{rem:closed}), and Theorem~\ref{thm:fam} below gives an infinite family of this kind, whose equations are Pfaffians. We study $\PP^1\times\PP^1$ in bidegree $(3,6)$ because this situation fails there in a small case: $\sigma_9(X)$ is a hypersurface, but no nonzero form of degree $10$ vanishes on it, so its equation has degree larger than $10$ and $D(10)<9$; by Theorem~\ref{thm:main}(d) below, the Waldschmidt constant is $28/25$, not $10/9$. For a smooth projective surface embedded by a sufficiently positive line bundle, Choi, Lacini, Park and Sheridan~\cite[Corollary~C]{CLPS} show that the ideal of $\sigma_k$ is generated by the forms of degree $k+1$ in $I_X^{(k)}$; by Theorem~\ref{thm:main}(b) below, the ideal of $\sigma_9(X)$ is generated by $\Phi$, of degree $28$ rather than $10$, so $\cO(3,6)$ is not in that range for $k=9$.

\begin{theorem}\label{thm:main}
Let $X\subset\PP^{27}$ be $\PP^1\times\PP^1$ embedded by $\cO(3,6)$.
\begin{enumerate}[(a)]
\item $\sigma_9(X)$ is a hypersurface and $\sigma_{10}(X)=\PP^{27}$; so the generic rank is $10$.
\item The irreducible equation $\Phi$ of $\sigma_9(X)$ has degree $28$.
\item $\ord_X\Phi=25$: the multiplicity of $\Phi$ is $25$ at a general point of $X$ and at least $25$ at every point of $X$.
\item $\ahat(X)=28/25$.
\item For every $n\ge1$,
\[
D(n)=\Big\lfloor\frac{8n+\lfloor n/28\rfloor}{9}\Big\rfloor .
\]
In particular $D(n)=\lfloor 8n/9\rfloor$ for $1\le n\le27$ and $D(28)=25>\lfloor 8\cdot28/9\rfloor$. The largest $n$ with $D(n)=\lfloor 8n/9\rfloor$ is $243$ (for $28\le n\le243$ both $D(n)=\lfloor 8n/9\rfloor$ and $D(n)>\lfloor 8n/9\rfloor$ occur), and the largest $n$ with $D(n)=\lfloor 9n/10\rfloor$ is $121$.
\end{enumerate}
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:main} concerns one variety, $\PP^1\times\PP^1$ in bidegree $(3,6)$ over $\C$, and gives exact values: the degree $28$, the multiplicity $25$, and $D(n)$ for every $n\ge1$, not only its growth rate. Part~(b) rests on an exact computation in modular arithmetic, described in full in Section~\ref{sec:comp} and Appendix~\ref{app:data}. The theorem does not give an explicit formula for $\Phi$, nor the degree or multiplicity of the secant hypersurfaces of $\PP^1\times\PP^1$ in other bidegrees; Theorem~\ref{thm:sechyp} takes the degree and multiplicity of a secant hypersurface as inputs and, under its hypotheses, derives from them the largest orders $D(n)$ and the Waldschmidt constant.

\medskip
Part~(a) is also a case of the classification of secant dimensions of Segre--Veronese embeddings of $\PP^1\times\PP^1$~\cite{CGG,BD,LP} (sources in the Credit paragraph): the embedding of bidegree $(d,e)$, $d\ge e\ge1$, is non-defective (every $\sigma_r$ has the expected dimension $\min\{3r-1,N-1\}$) unless $e=2$ and $d$ is even (here $(d,e)=(6,3)$, so $e\ne2$). The content of the theorem is in (b) and (c). Two bounds frame $D(n)$: the generic rank gives $D(n)\le\lfloor 9n/10\rfloor$ (Corollary~\ref{cor:genericbound}), and a $9\times9$ minor of a catalecticant matrix (a matrix of the coordinates whose entries depend only on sums of row and column indices, defined in the proof of (e)) gives $D(n)\ge\lfloor 8n/9\rfloor$. By (e), $D(n)/n$ tends to $25/28$, strictly between $8/9$ and $9/10$; already at $n=10$, $D(10)=8<9$, because no nonzero form of degree $10$ vanishes on $\sigma_9(X)$ (Remark~\ref{rem:closed}).

\paragraph{The idea of the proof.} The equation $\Phi$ divides the determinant of a $37\times37$ matrix of linear forms (built from a vector bundle as in Landsberg and Ottaviani~\cite{LO}) whose rank is at most $4$ on $\widehat X$, so the determinant has multiplicity at least $37-4=33$ along $X$. Once $\deg\Phi=28$ is known, the cofactor has degree $9$, does not vanish on $\sigma_9(X)$, and therefore has multiplicity at most $8$ along $X$; so $\ord_X\Phi\ge33-8=25$, and the generic rank gives $\ord_X\Phi\le\lfloor 9\cdot28/10\rfloor=25$. The degree is fixed by restricting two such determinants to lines over prime fields: the restricted equation divides the greatest common divisor of the restricted determinants (Lemma~\ref{lem:gcd}), so its degree is a sum of degrees of irreducible factors of that gcd, and three lines leave only $28$. Part (d) then follows from the following statement, and part (e) from it together with a $9\times9$ catalecticant minor that vanishes on $\sigma_8(X)$ (proof of (e)).

\begin{theorem}\label{thm:sechyp}
Let $X\subset\PP^{N-1}$ be irreducible and nondegenerate with generic rank $R\ge2$, and suppose $\sigma_{R-1}(X)$ is a hypersurface with irreducible equation $\Phi$ of degree $d$ and $\mu=\ord_X\Phi$.
\begin{enumerate}[(a)]
\item For every $n\ge1$, every nonzero form of degree $n$ has order along $X$ at most
\[
\max_{k\in\Z,\ 0\le k\le n/d}\Big(k\mu+\Big\lfloor\frac{(R-2)(n-kd)}{R-1}\Big\rfloor\Big).
\]
(In the proof, $k$ is the exponent of the largest power of $\Phi$ that divides the form.)
\item If $\mu/d\ge(R-2)/(R-1)$, then $\ahat(X)=d/\mu$.
\item If $R\ge3$ and some nonzero form of degree $R-1$ vanishes on $\sigma_{R-2}(X)$, then for every $n\ge1$, $D(n)$ equals the maximum in~(a).
\end{enumerate}
\end{theorem}

When a nonzero form of degree exactly $R$ vanishes on $\sigma_{R-1}(X)$, the upper bound $\lfloor(R-1)n/R\rfloor$ is attained for every $n$ (Remark~\ref{rem:closed}). Theorem~\ref{thm:fam} gives an infinite family of this kind.

\begin{theorem}\label{thm:fam}
Let $m\ge2$, let $X_m\subset\PP^{N-1}$, $N=3m(m+1)/2$, be $\PP^2\times\PP^{m-1}$ embedded by $\cO(1,2)$, and let $R=\lfloor 3m/2\rfloor$. Then the generic rank of $X_m$ is $R$, there is a nonzero form of degree $R$ and order exactly $R-1$ along $X_m$ that vanishes on $\sigma_{R-1}(X_m)$ (a principal Pfaffian of the matrix $S_v$ of Section~\ref{sec:fam}), and for every $n\ge1$
\[
D(n)=\Big\lfloor\frac{(R-1)n}{R}\Big\rfloor,\qquad \ahat(X_m)=\frac{R}{R-1}.
\]
\end{theorem}

For example, for $m=2$, $X_2$ is $\PP^2\times\PP^1$ in $\PP^8$, $R=3$, $S_v$ is $6\times6$, and its Pfaffian is a cubic that vanishes on $\sigma_2(X_2)$ and has order $2$ along $X_2$; so $D(n)=\lfloor2n/3\rfloor$ for every $n\ge1$ and $\ahat(X_2)=3/2$.

\paragraph{Credit.} The classification of secant dimensions, which gives an alternative proof of Theorem~\ref{thm:main}(a), is stated by Catalisano, Geramita and Gimigliano~\cite[Theorem~2.1]{CGG} (their proof is omitted there; Laface and Postinghel~\cite[Sections~2 and~5]{LP} refer to proofs by Laface~\cite[Proposition~5.2]{La} and by Van Tuyl~\cite{VT}), proved by Baur and Draisma~\cite[Theorem~1.1]{BD}, and is part of the classification for every $(\PP^1)^r$ by Laface and Postinghel~\cite[Theorem~2.2]{LP}. We do not claim Lemmas~\ref{lem:add}, \ref{lem:minors}, \ref{lem:deriv} and~\ref{lem:joinfill} as new; they are proved here to keep the note self-contained. Lemma~\ref{lem:sec}(a) is a theorem of Catalano-Johnson as stated by Sullivant~\cite[Theorem~2.1]{Sul} (see also~\cite[Proposition~4.5]{SS}), and Lemma~\ref{lem:sec}(b) is, in its boundary case, a theorem of Sidman and Sullivant~\cite[Theorem~4.1]{SS}. The matrices of Section~\ref{sec:flat} follow the vector bundle method of Landsberg and Ottaviani~\cite[Proposition~5.1.1]{LO}. The Pfaffian equations in Theorem~\ref{thm:fam} are those of Ottaviani~\cite[Theorem~4.1]{Ott} and Cartwright, Erman and Oeding~\cite[Theorem~1.1, Lemma~2.3]{CEO}, and its generic rank is from Abo and Brambilla~\cite[Corollary~1.4]{AB}; for even $m\ge4$, the Remark after~\cite[Theorem~4.1]{Ott} states that $\sigma_{R-1}(X_m)$ is a hypersurface of degree $R$ with equation $\Pf(S_v)$, and that this can be proved as in a lemma of Strassen cited there.

To our knowledge, the degree and multiplicity in Theorem~\ref{thm:main} are new. Theorem~\ref{thm:sechyp} combines Corollary~\ref{cor:genericbound} and Lemma~\ref{lem:deriv} with unique factorization, and Theorem~\ref{thm:fam} applies Remark~\ref{rem:closed} to the Pfaffian equations of~\cite{Ott,CEO}, with the generic rank from~\cite{AB}. Kumar and Mukundan's Waldschmidt constants are in~\cite[Theorems~4.1, 4.4, 4.6]{KM}; Remark~\ref{rem:closed} gives the case of $2\times2$ minors in their Theorems~4.1(1) and~4.4(1).

\section{Orders along a variety}\label{sec:prelim}

Throughout, $X\subset\PP^{N-1}$ is irreducible and nondegenerate, so $\widehat X$ spans $\C^N$, and $\widehat\sigma_r$ denotes the cone over $\sigma_r(X)$, the closure of $\{x_1+\dots+x_r:\ x_i\in\widehat X\}$. For a form $F$ of degree $n$ let $\widetilde F$ be its polarization, the symmetric $n$-linear form with $\widetilde F(x,\dots,x)=F(x)$. By Taylor's formula $F(x+y)=\sum_{j=0}^n\binom nj\widetilde F(x^{n-j},y^j)$, where $x^{n-j}$ means $n-j$ arguments equal to $x$. The term of degree $j$ in $y$ vanishes identically if and only if $\widetilde F(x^{n-j},y_1,\dots,y_j)=0$ for all $y_1,\dots,y_j$, so
\begin{equation}\label{eq:taylor}
\ord_xF\ge m\iff \widetilde F(x^{n-j},y_1,\dots,y_j)=0\ \text{ for all } 0\le j\le\min(m-1,n) \text{ and all } y_1,\dots,y_j\in\C^N .
\end{equation}
Since $F$ is homogeneous, $\ord_{\lambda x}F=\ord_xF$ for $\lambda\ne0$. A partial derivative lowers $\ord_x$ by at most one at every point.

\begin{lemma}\label{lem:add}
For nonzero forms $F,G$, $\ord_X(FG)=\ord_XF+\ord_XG$.
\end{lemma}

\begin{proof}
At a point $x$, the lowest homogeneous parts of the Taylor expansions of $F$ and $G$ at $x$ multiply to the lowest part for $FG$, which is nonzero because a polynomial ring is a domain; so $\ord_x(FG)=\ord_xF+\ord_xG$. The set of $x\in\widehat X$ with $\ord_xF>\ord_XF$ is closed (vanishing of derivatives) and proper, so $\ord_xF=\ord_XF$ on a dense open subset of the irreducible $\widehat X$; likewise for $G$. At a point of both open sets, $\ord_x(FG)=\ord_XF+\ord_XG$, and $\ord_x(FG)\ge\ord_XF+\ord_XG$ everywhere.
\end{proof}

\begin{lemma}\label{lem:sec}
Let $F$ be a form of degree $n$.
\begin{enumerate}[(a)]
\item If $F$ vanishes on $\sigma_r(X)$, then $\ord_XF\ge r$.
\item If $\ord_XF\ge m$ and $r(n-m)<n$, then $F$ vanishes on $\sigma_r(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x\in\widehat X$, $0\le j\le\min(r-1,n)$ and $y_1,\dots,y_j\in\widehat X$. The polynomial $F(a_0x+a_1y_1+\dots+a_jy_j)$ in independent variables $a_0,\dots,a_j$ vanishes identically, because $a_0x+\sum a_iy_i\in\widehat\sigma_{j+1}\subseteq\widehat\sigma_r$. Its coefficient of $a_0^{n-j}a_1\cdots a_j$ is $\frac{n!}{(n-j)!}\widetilde F(x^{n-j},y_1,\dots,y_j)$, so this value is $0$. As $\widehat X$ spans $\C^N$ and $\widetilde F$ is multilinear, it is $0$ for all $y_1,\dots,y_j\in\C^N$, and~\eqref{eq:taylor} gives $\ord_xF\ge r$. (If $n<r$, the case $j=n$ shows $F=0$.)

(b) Let $x_1,\dots,x_r\in\widehat X$. Expanding,
$F(\sum_ia_ix_i)=\sum_k\binom{n}{k_1,\dots,k_r}\prod_ia_i^{k_i}\,\widetilde F(x_1^{k_1},\dots,x_r^{k_r})$ over $k_1+\dots+k_r=n$. Since $n>r(n-m)$, every $k$ has some $k_i\ge n-m+1$, and then $\widetilde F(x_i^{k_i},\dots)$ has at most $m-1$ other arguments, so it vanishes by~\eqref{eq:taylor}. Hence $F$ vanishes on all sums of $r$ points of $\widehat X$, and on their closure $\widehat\sigma_r$.
\end{proof}

(Attribution only; not used below.) In the boundary case $n=r(n-m)+1$, part~(b) is~\cite[Theorem~4.1]{SS}, stated there for the $(r-1)(d-1)$-th prolongation of the forms of degree $d=n-m+1$ vanishing on $X$ (the $k$-th prolongation of a space of forms of degree $d$ is the space of forms of degree $d+k$ whose partial derivatives of order $k$ all lie in it); in characteristic $0$ these are, by Euler's identity, the forms of degree $n$ and order at least $m$ along $X$. The general case follows from the boundary case applied to the partial derivatives of $F$ of order $n-r(n-m)-1$, again by Euler's identity; see also~\cite[Proposition~2.3]{Sul}.

\begin{corollary}\label{cor:genericbound}
(a) A nonzero form of degree $n$ that does not vanish on $\sigma_r(X)$ has order at most $\lfloor(r-1)n/r\rfloor$ along $X$. (b) If $\sigma_R(X)=\PP^{N-1}$, then $D(n)\le\lfloor(R-1)n/R\rfloor$ for every $n\ge1$.
\end{corollary}

\begin{proof}
(a) By Lemma~\ref{lem:sec}(b), $m=\ord_XF$ satisfies $r(n-m)\ge n$. (b) is (a) with $r=R$.
\end{proof}

\begin{lemma}\label{lem:minors}
Let $M(v)$ be a matrix whose entries are linear forms in $v\in\C^N$, with $\rk M(x)\le\rho$ for every $x\in\widehat X$.
\begin{enumerate}[(a)]
\item Every $r\times r$ minor $\Delta$ with $r>\rho$ has $\ord_X\Delta\ge r-\rho$, and vanishes on $\sigma_k(X)$ whenever $k\rho<r$.
\item If $M$ is skew-symmetric, every principal Pfaffian $\Pi$ of size $2q>\rho$ has $\ord_X\Pi\ge(2q-\rho)/2$.
\item A skew-symmetric matrix of rank $q$ has a nonsingular principal $q\times q$ submatrix.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x\in\widehat X$ and $y\in\C^N$; restrict to the $r$ rows and columns of $\Delta$, so $\Delta(x+ty)=\det(A+tB)$ with $\rk A\le\rho$. Expanding the determinant multilinearly in the columns, a term that takes more than $\rho$ columns from $A$ vanishes, so every term has a factor $t^{j}$ with $j\ge r-\rho$. Writing $\Delta(x+ty)=\sum_jt^jT_j(y)$ with $T_j$ the Taylor component of degree $j$ at $x$, we get $T_j=0$ for $j<r-\rho$, that is, $\ord_x\Delta\ge r-\rho$. On $\widehat\sigma_k$ the rank is at most $k\rho$ (subadditivity of rank on sums, and closedness), so $\Delta$ vanishes there when $k\rho<r$.
(b) $\Pi^2$ is a principal minor of size $2q$, so $2\ord_x\Pi=\ord_x(\Pi^2)\ge2q-\rho$ at every $x\in\widehat X$.
(c) Let $I$ index $q$ linearly independent rows of the skew matrix $S$. Write $S_{I*}$ for the rows of $S$ indexed by $I$, $S_{*I}$ for the columns of $S$ indexed by $I$, and $S_{II}$ for the principal submatrix on $I$; since $S^T=-S$, we have $S_{I*}^T=-S_{*I}$. Every row of $S$ is a combination of the rows in $I$, so $S=CS_{I*}$ for some matrix $C$. Then $S=-S^T=-S_{I*}^TC^T=S_{*I}C^T$, and restricting to the rows in $I$ gives $S_{I*}=S_{II}C^T$, so $q=\rk S_{I*}\le\rk S_{II}$.
\end{proof}

\begin{lemma}\label{lem:deriv}
Let $G$ be a nonzero form of degree $e\ge1$ with $\ord_XG\ge e-1$. Then for every $n\ge0$ there is a nonzero form of degree $n$ with order at least $\lfloor(e-1)n/e\rfloor$ along $X$.
\end{lemma}

\begin{proof}
Write $n=pe+s$ with $0\le s<e$. For $s=0$ take $G^p$. For $s\ge1$, some partial derivative $\partial^\beta G$ of order $|\beta|=e-s$ is nonzero (if all partial derivatives of order $k$ vanished, iterating Euler's identity would give $e(e-1)\cdots(e-k+1)G=0$); it has degree $s$ and order at least $(e-1)-(e-s)=s-1$. Then $G^p\,\partial^\beta G\ne0$ has degree $n$ and order at least $p(e-1)+s-1=\lfloor(e-1)n/e\rfloor$ (Lemma~\ref{lem:add}), since $(e-1)n/e=p(e-1)+s-s/e$ and $0<s/e<1$.
\end{proof}

\begin{lemma}\label{lem:joinfill}
If $\sigma_r(X)\ne\PP^{N-1}$, then $\sigma_{r+1}(X)\ne\sigma_r(X)$. In particular, if $\sigma_{r}(X)$ is a hypersurface, then $\sigma_{r+1}(X)=\PP^{N-1}$ and the generic rank is $r+1$.
\end{lemma}

\begin{proof}
$\sigma_{r+1}(X)$ is the closure of the union of the lines joining points of $\sigma_r(X)$ to points of $X$. If $\sigma_{r+1}(X)=\sigma_r(X)=:Y$, then every line joining a point of $Y$ to a point of $X$ lies in $Y$, so every point of $X$ is a vertex of the cone $Y$ (a vertex of $Y$ is a point $p$ such that the line through $p$ and any other point of $Y$ lies in $Y$). The vertices of $Y$ form a linear space (if $p,q$ are vertices of $\widehat Y$ and $y\in\widehat Y$, then $y+ap+bq\in\widehat Y$), which contains the nondegenerate $X$, so $Y=\PP^{N-1}$. For the second sentence, $\sigma_{r+1}(X)$ is irreducible and strictly contains the hypersurface $\sigma_r(X)$.
\end{proof}

\section{Secant hypersurfaces and Waldschmidt constants}\label{sec:sechyp}

\begin{proof}[Proof of Theorem~\ref{thm:sechyp}]
(a) Let $F\ne0$ have degree $n$ and write $F=\Phi^kH$ with $\Phi\nmid H$; then $kd\le n$. Since $\sigma_{R-1}(X)$ is an irreducible hypersurface, its ideal is $(\Phi)$, so $H$ does not vanish on $\sigma_{R-1}(X)$. By Lemma~\ref{lem:add} and Corollary~\ref{cor:genericbound}(a) with $r=R-1$ (if $n=kd$, $H$ is a constant of order $0$),
\[
\ord_XF=k\mu+\ord_XH\le k\mu+\Big\lfloor\frac{(R-2)(n-kd)}{R-1}\Big\rfloor .
\]
(b) $\Phi^k$ has degree $kd$ and order $k\mu$, so $\alpha(k\mu)\le kd$ and $\ahat(X)\le d/\mu$. Conversely each term of the maximum in (a) is at most
$\frac{(R-2)n}{R-1}+k\big(\mu-\frac{(R-2)d}{R-1}\big)\le\frac{(R-2)n}{R-1}+\frac nd\big(\mu-\frac{(R-2)d}{R-1}\big)=\frac{n\mu}{d}$, using $k\le n/d$ and $\mu-(R-2)d/(R-1)\ge0$. So a nonzero form of order at least $m$ has degree at least $md/\mu$, $\alpha(m)\ge md/\mu$ for every $m$, and $\ahat(X)=d/\mu$.
(c) Let $G$ be a nonzero form of degree $R-1$ vanishing on $\sigma_{R-2}(X)$. By Lemma~\ref{lem:sec}(a), $\ord_XG\ge R-2$. Given $n$ and an integer $k$ with $0\le k\le n/d$, Lemma~\ref{lem:deriv} with $e=R-1$ gives a nonzero form $H$ of degree $n-kd$ and order at least $\lfloor(R-2)(n-kd)/(R-1)\rfloor$, and $\Phi^kH$ has degree $n$ and order at least the $k$-th term of the maximum (Lemma~\ref{lem:add}). With (a), $D(n)$ equals the maximum.
\end{proof}

\begin{remark}\label{rem:closed}
If $R$ is the generic rank and some nonzero form $G$ of degree $R$ vanishes on $\sigma_{R-1}(X)$, then $\ord_XG\ge R-1$ by Lemma~\ref{lem:sec}(a), Lemma~\ref{lem:deriv} gives $D(n)\ge\lfloor(R-1)n/R\rfloor$, and Corollary~\ref{cor:genericbound}(b) gives equality for every $n\ge1$; so $\ahat(X)=R/(R-1)$. When $\sigma_{R-1}(X)$ is a hypersurface, its irreducible equation $\Phi$ divides $G$, so $d=\deg\Phi\le R$; $\Phi$ has order $\mu\ge R-1$ along $X$ (Lemma~\ref{lem:sec}(a)), and $\mu\le\lfloor(R-1)d/R\rfloor\le d-1$ (Corollary~\ref{cor:genericbound}(b)); so $d\ge R$, hence $d=R$ and $\mu=R-1$, and this is the case $d=R$ of Theorem~\ref{thm:sechyp}. Conversely, by Lemma~\ref{lem:sec}(b) with $n=R$, $m=r=R-1$, every form of degree $R$ and order at least $R-1$ vanishes on $\sigma_{R-1}(X)$; so $D(R)=R-1$ holds exactly when such a $G$ exists.
\end{remark}

\section{A degree certificate}\label{sec:gcd}

For a multiset of positive integers $\delta_1,\dots,\delta_\ell$ (with repetition) let $\Sigma(\delta)$ be the set of sums $\sum_{i\in J}\delta_i$ over nonempty $J\subseteq\{1,\dots,\ell\}$.

\begin{lemma}\label{lem:gcd}
Let $\Phi\in\Z[v_1,\dots,v_N]$ be homogeneous of degree $d\ge1$, primitive and irreducible over $\Q$. Let $M_1,M_2$ be square matrices whose entries are linear forms with integer coefficients, with $\Phi\mid\det M_i$ in $\Q[v]$ for $i=1,2$. Let $p$ be a prime and $v_0,v_1\in\Z^N$ with $\det M_1(v_1)\not\equiv0\pmod p$. Put $f_i(t)=\det M_i(v_0+tv_1)\bmod p\in\F_p[t]$ and $g=\gcd(f_1,f_2)$. Then $\Phi(v_0+tv_1)\bmod p$ has degree exactly $d$ and divides $g$. Consequently $d\le\deg g$, and $d\in\Sigma(\delta)$, where $\delta$ is the multiset of degrees of the irreducible factors of $g$ over $\F_p$, counted with multiplicity.
\end{lemma}

\begin{proof}
Write $\det M_i=\Phi h_i$ with $h_i\in\Q[v]$. If $\det M_i=0$, then $h_i=0$. Otherwise write $h_i=c\,h_i^0$ with $h_i^0\in\Z[v]$ primitive and $c\in\Q\setminus\{0\}$; then $\Phi h_i^0$ is primitive by Gauss's lemma, so $|c|$ is the content of the integer polynomial $\det M_i=c\,\Phi h_i^0$, hence $c\in\Z$ and $h_i\in\Z[v]$. Hence $f_i(t)=\Phi(v_0+tv_1)\,h_i(v_0+tv_1)$ modulo $p$. The coefficient of $t^d$ in $\Phi(v_0+tv_1)$ is $\Phi(v_1)$, and $\Phi(v_1)h_1(v_1)=\det M_1(v_1)\not\equiv0$, so $\Phi(v_0+tv_1)\bmod p$ is nonzero of degree exactly $d$. It divides $f_1$ and $f_2$ (possibly $f_2=0$), hence $g$. By unique factorization in $\F_p[t]$, the multiset of degrees of its irreducible factors is a sub-multiset of $\delta$, with sum $d$.
\end{proof}

So $d$ lies in the intersection of the sets $\Sigma(\delta)$ over all lines and primes tried; Lemma~\ref{lem:gcd} needs no genericity of the lines, only the stated nonvanishing.

\section{The surface \texorpdfstring{$\PP^1\times\PP^1$}{P1 x P1} in bidegree \texorpdfstring{$(3,6)$}{(3,6)}}\label{sec:grid}

\subsection{Coordinates}
For integers $a,b$ let $S(a,b)$ be the space of bihomogeneous forms of bidegree $(a,b)$ in $s=(s_0,s_1)$ and $u=(u_0,u_1)$, with basis the monomials $\omega_{ij}=s_0^{a-i}s_1^iu_0^{b-j}u_1^j$, $0\le i\le a$, $0\le j\le b$ ($S(a,b)=0$ if $a<0$ or $b<0$). Let $V=S(3,6)^*\cong\C^{28}$ with coordinates $v_{ij}=v(\omega_{ij})$, $0\le i\le3$, $0\le j\le6$. For $z=(s,u)$ the evaluation functional $\mathrm{ev}_z(f)=f(s,u)$ has coordinates $v_{ij}=s_0^{3-i}s_1^iu_0^{6-j}u_1^j$; these points form the cone $\widehat X$ over $X=\PP^1\times\PP^1$ embedded by $\cO(3,6)$, and with $s_0=u_0=1$, $s_1=\xi$, $u_1=\eta$ they are $v_{ij}=\xi^i\eta^j$.

\subsection{Two flattenings}\label{sec:flat}
We want a square matrix of linear forms whose rank on $\widehat X$ is small (here $4$) compared with its size (here $37$): by Lemma~\ref{lem:minors}(a), its determinant then vanishes on $\sigma_9(X)$, since $9\cdot4<37$, and has order at least $37-4=33$ along $X$. Such matrices come from vector bundles, as in Landsberg and Ottaviani~\cite{LO}. The bidegrees below were found by a computer search over presentations of bundles; what makes them work is that $\dim A=\dim K=37$ and that the rank on $\widehat X$ is at most $4$ (Lemma~\ref{lem:flat}).

Let $a_1=a_2=a_5=(1,3)$, $a_3=(0,3)$, $a_4=(2,2)$, $b=(-1,2)$ and $L=(3,6)$. For $k=1,\dots,5$ let $\psi_k\in S(a_k-b)$, of bidegrees $(2,1),(2,1),(1,1),(3,0),(2,1)$, not all zero, with integer coefficients. Put
\[
A=\bigoplus_{k=1}^5S(a_k)\ (\dim 37),\qquad K=\Big\{(t_k)\in\bigoplus_{k=1}^5S(L-a_k):\ \sum_k\psi_kt_k=0\ \text{in } S(4,4)\Big\},
\]
where $\bigoplus_kS(L-a_k)$ has dimension $12+12+16+10+12=62$ and $S(4,4)$ has dimension $25$. Here $f_kt_k\in S(a_k+L-a_k)=S(L)=S(3,6)$, so $v(\sum_kf_kt_k)$ is defined, and $\psi_kt_k\in S(a_k-b+L-a_k)=S(L-b)=S(4,4)$; $\dim A=8+8+4+9+8=37$, and $\dim K\ge62-25=37$, with equality exactly when the $25\times62$ matrix of $t\mapsto\sum_k\psi_kt_k$ has rank $25$, which is (C1) below. So for both choices of Appendix~\ref{app:data}, $M(v)$ is a square matrix of size $37$. For $v\in V$ let $M(v)$ be the matrix of the bilinear form $A\times K\to\C$, $(f,t)\mapsto v\big(\sum_kf_kt_k\big)$, with respect to the monomial basis of $A$ and a basis of $K$; its entries are linear forms in $v$. In the language of~\cite[Proposition~5.1.1]{LO}, $M(v)$ is the map $A^E_v$ for $E=\mathrm{coker}(\cO(b)\xrightarrow{\psi}\bigoplus_k\cO(a_k))$, a vector bundle of rank $4$ when the $\psi_k$ have no common zero (as for both choices in Appendix~\ref{app:data}), and $L=\cO(3,6)$; the proof below does not use this.

\begin{lemma}\label{lem:flat}
(a) $\rk M(x)\le4$ for every $x\in\widehat X$. (b) If $\dim K=37$, then $\det M$ is a form of degree $37$, possibly zero, that vanishes on $\sigma_9(X)$ and has order at least $33$ along $X$. (It is nonzero for the two choices of Appendix~\ref{app:data}, by (C2) below.)
\end{lemma}

\begin{proof}
(a) Let $x=\lambda\,\mathrm{ev}_z$. Then $M(x)(f,t)=\lambda\sum_kf_k(z)t_k(z)$, a bilinear form that factors through $f\mapsto(f_k(z))_k\in\C^5$ and $t\mapsto(t_k(z))_k$, and the latter lies in $\{w\in\C^5:\sum_k\psi_k(z)w_k=0\}$. If $\psi(z)=(\psi_k(z))_k\ne0$, that space has dimension $4$, so $\rk M(x)\le4$. The $z$ with $\psi(z)\ne0$ are dense in $\PP^1\times\PP^1$, and $\rk M\le4$ is a closed condition, so it holds on all of $\widehat X$. (b) Lemma~\ref{lem:minors}(a) with $r=37$, $\rho=4$: order at least $33$, and vanishing on $\sigma_9$ since $9\cdot4<37$.
\end{proof}

Appendix~\ref{app:data} lists two choices $\psi_A,\psi_B$ and the basis of $K$ used; we write $M_A,M_B$ for the resulting matrices. They are integer matrices of linear forms.

\subsection{What was computed}\label{sec:comp}

The following facts about $M_A$, $M_B$ and $X$ were computed exactly.
\begin{enumerate}[(C1)]
\item \emph{The kernel $K$.} For $\psi_A$ and for $\psi_B$ the $25\times62$ integer matrix of $t\mapsto\sum_k\psi_kt_k$ has rank $25$ over $\Q$ (exact rational arithmetic), so $\dim K=37$; the integer basis of $K$ lies in the kernel (checked in exact integer arithmetic).
\item \emph{Nonvanishing.} On each of the three lines of Appendix~\ref{app:data} (primes $1000003$, $32003$, $32003$), $\det M_A(v_1)\not\equiv0$ and $\det M_B(v_1)\not\equiv0\pmod p$. So $\det M_A$ and $\det M_B$ are nonzero forms of degree $37$.
\item \emph{Dimension.} The Jacobian matrix of $(\lambda_l,\xi_l,\eta_l)_{l\le9}\mapsto\sum_{l=1}^9\lambda_l(\xi_l^i\eta_l^j)_{i,j}$ has rank $27$ modulo the prime $p=2^{31}-1$ at the integer point with all $\lambda_l=1$ and
\[(\xi_l,\eta_l)_{l=1}^{9}=(21,27),\,(10,12),\,(28,26),\,(22,5),\,(8,9),\,(16,2),\,(7,27),\,(25,3),\,(9,7):\]
with rows ordered as in Appendix~\ref{app:data} and columns ordered $\lambda_1,\xi_1,\eta_1,\dots,\lambda_9,\xi_9,\eta_9$, the $27\times27$ minor of the first $27$ rows is $\equiv114813998\pmod p$. The Jacobian is a $28\times27$ integer matrix, and a $27\times27$ minor that is nonzero modulo $p$ is nonzero over $\Q$; so the differential of the parametrization of $\widehat\sigma_9$ has rank $27$ at this point, and the closure of its image, $\widehat\sigma_9$, has dimension at least $27$.
\item \emph{Restricted determinants and their gcd.} On each line, $f_i(t)=\det M_i(v_0+tv_1)\bmod p$ was obtained by computing $\det M_i(v_0+tv_1)$ modulo $p$ at $t=0,1,\dots,37$ by Gaussian elimination and interpolating; this determines the polynomial exactly, since its degree is at most $37$. The gcd $g$ of $f_A,f_B$ in $\F_p[t]$ and the degrees of its irreducible factors are:
\begin{center}
\begin{tabular}{llll}
line & $p$ & $\deg g$ & irreducible factor degrees of $g$\\\hline
1 & $1000003$ & $28$ & $1,3,10,14$\\
2 & $32003$ & $28$ & $1,1,7,19$\\
3 & $32003$ & $28$ & $2,3,7,16$
\end{tabular}
\end{center}
\end{enumerate}
\paragraph{How the computations were checked.} The factorizations over $\F_p$ were computed by distinct-degree factorization and confirmed with the computer algebra system GAP, and a separately written program (listed in the README of the source archive) recomputed the certificate with its own relations and lines. Appendix~\ref{app:data} contains everything needed to repeat (C1), (C2) and (C4), and (C3) gives its point; any integer point at which the Jacobian has rank $27$ modulo a prime will do (part~(a) also follows from~\cite[Theorem~1.1]{BD}). The programs and their outputs are in the directory \texttt{anc/computations} of the source archive, which is also the Zenodo copy of this version; its README gives the commands, the software (Python 3.12.16, SymPy 1.14.0, GAP 4.16.1), the run times and the exact arithmetic. The README says which program reproduces which of (C1)--(C4) and the leading coefficients of Appendix~\ref{app:data}; the one for (C1), (C2) and (C4) works from the data printed there and runs in 14 seconds, and another is the search that produced the lines. The values $28$ and $25$ were first suggested by a floating-point computation with monodromy loops and a trace test, following Daleo, Hauenstein and Oeding~\cite[Sect.~3, Figure~1]{DHO}; that computation is not used here.

\subsection{Proof of the main theorem}\label{sec:proof}

\emph{(a)} A parameter count gives $\dim\sigma_9(X)\le9\cdot3-1=26$, and (C3) gives $\dim\sigma_9(X)\ge26$; so $\sigma_9(X)$ is a hypersurface. By Lemma~\ref{lem:joinfill}, $\sigma_{10}(X)=\PP^{27}$ and the generic rank is $R=10$.

\emph{(b)} $\sigma_9(X)$ is irreducible and defined over $\Q$ (it is the closure of the image of a map defined over $\Q$), so its ideal is generated by a form $\Phi$ with integer coefficients, which we take primitive; $\Phi$ is irreducible over $\C$, hence over $\Q$. By Lemma~\ref{lem:flat} and (C1), $\det M_A$ and $\det M_B$ vanish on $\sigma_9(X)$, so $\Phi$ divides both. By (C2), Lemma~\ref{lem:gcd} applies on each line of (C4), with $M_1=M_A$, $M_2=M_B$. The three sets $\Sigma(\delta)$ are
\begin{align*}
\text{line 1: }&\{1,3,4,10,11,13,14,15,17,18,24,25,27,28\},\\
\text{line 2: }&\{1,2,7,8,9,19,20,21,26,27,28\},\\
\text{line 3: }&\{2,3,5,7,9,10,12,16,18,19,21,23,25,26,28\},
\end{align*}
and their intersection is $\{28\}$. So $d=\deg\Phi=28$.

\emph{(c)} By (b), $\det M_A=\Phi\,H_A$ with $H_A$ a nonzero form of degree $37-28=9$. Since $\deg H_A<28$, $\Phi\nmid H_A$, so $H_A$ does not vanish on $\sigma_9(X)$, and Corollary~\ref{cor:genericbound}(a) with $r=9$, $n=9$ gives $\ord_XH_A\le8$. By Lemmas~\ref{lem:flat}(b) and~\ref{lem:add}, $\ord_X\Phi=\ord_X\det M_A-\ord_XH_A\ge33-8=25$. By Corollary~\ref{cor:genericbound}(b) with $R=10$, $\ord_X\Phi\le\lfloor9\cdot28/10\rfloor=25$. So $\mu=25$.

\emph{(d)} Theorem~\ref{thm:sechyp}(b) with $R=10$, $d=28$, $\mu=25$: $25/28\ge8/9$ (that is, $225\ge224$), so $\ahat(X)=28/25$.

\emph{(e)} Let $C(v)$ be the $9\times10$ matrix with rows indexed by $(a,c)\in\{0,1,2\}^2$, columns by $(b,e)\in\{0,1\}\times\{0,\dots,4\}$, and entries $v_{a+b,\,c+e}$. ($C$ is a catalecticant matrix: its entry depends only on the sums $a+b$ and $c+e$.) At $v=\mathrm{ev}_z$ the entry in row $(a,c)$ and column $(b,e)$ is the product of $s_0^{2-a}s_1^au_0^{2-c}u_1^c$ and $s_0^{1-b}s_1^bu_0^{4-e}u_1^e$, so $\rk C\le1$ on $\widehat X$. At a sum of nine points $(\xi_l^i\eta_l^j)_{i,j}$, $C=B_1B_2^T$ with $B_1=(\xi_l^a\eta_l^c)$ of size $9\times9$ and $B_2=(\xi_l^b\eta_l^e)$ of size $10\times9$; since the monomials $\xi^a\eta^c$ (resp.\ $\xi^b\eta^e$) are linearly independent functions, for suitable points $B_1$ is invertible and $B_2$ has rank $9$, so $\rk C=9$ there. Hence some $9\times9$ minor $G$ of $C$ is a nonzero form of degree $9$, and by Lemma~\ref{lem:minors}(a) ($\rho=1$, $k=8$) it vanishes on $\sigma_8(X)$; by Lemma~\ref{lem:minors}(a) and Lemma~\ref{lem:deriv} it also gives $D(n)\ge\lfloor8n/9\rfloor$. Theorem~\ref{thm:sechyp}(c) gives, for every $n\ge1$,
\[
D(n)=\max_{k\in\Z,\ 0\le k\le n/28}\Big(25k+\Big\lfloor\frac{8(n-28k)}{9}\Big\rfloor\Big)=\max_{k\in\Z,\ 0\le k\le n/28}\Big\lfloor\frac{8n+k}{9}\Big\rfloor=\Big\lfloor\frac{8n+\lfloor n/28\rfloor}{9}\Big\rfloor ,
\]
since $25k$ is an integer and $25k+8(n-28k)/9=(8n+k)/9$, and because the middle expression is nondecreasing in $k$. For $n\le27$ the last value is $\lfloor8n/9\rfloor$; for $n=28$ it is $\lfloor225/9\rfloor=25$, while $\lfloor224/9\rfloor=24$. In general $D(n)>\lfloor8n/9\rfloor$ if and only if $(8n\bmod9)+\lfloor n/28\rfloor\ge9$; this holds for $n\ge252$, where $\lfloor n/28\rfloor\ge9$, and for $244\le n\le251$, where $\lfloor n/28\rfloor=8$ and $9\nmid n$, but not for $n=243$, where $9\mid n$ and $\lfloor n/28\rfloor=8$. For $n\ge122$ let $k=\lfloor n/28\rfloor$; then $D(n)\le(8n+k)/9$ and $\lfloor9n/10\rfloor\ge(9n-9)/10$, and $(8n+k)/9<(9n-9)/10$ is equivalent to $n>10k+81$, which holds for $k\le4$ because $n\ge122$, and for $k\ge5$ because $n\ge28k>10k+81$; so $D(n)<\lfloor9n/10\rfloor$ for every $n\ge122$, while $D(121)=\lfloor972/9\rfloor=108=\lfloor1089/10\rfloor$. Finally $D(n)/n\to(8+1/28)/9=25/28$, and $8/9<25/28<9/10$ since $224<225$ and $250<252$.
\qed

\section{The family \texorpdfstring{$\PP^2\times\PP^{m-1}$}{P2 x P(m-1)} in bidegree \texorpdfstring{$(1,2)$}{(1,2)}}\label{sec:fam}

Write $v\in\C^3\otimes S^2\C^m$ by its three symmetric $m\times m$ slices $P,Q,W$, and let
\[
S_v=\begin{pmatrix}0&P&Q\\-P&0&W\\-Q&-W&0\end{pmatrix},
\]
a skew-symmetric $3m\times3m$ matrix of linear forms; it is the matrix $S_\varphi$ of~\cite[Sect.~4]{Ott} and, up to renaming the slices and the sign of one, the matrix~(2) of~\cite[Theorem~1.1]{CEO}. The cone $\widehat X_m$ consists of the tensors $\lambda\,c\otimes w^2$, $c\in\C^3$, $w\in\C^m$.

\begin{proof}[Proof of Theorem~\ref{thm:fam}]
\emph{Rank on $X_m$.} At $v=c\otimes w^2$ the slices are $c_1ww^T,c_2ww^T,c_3ww^T$, so $S_v=K_c\otimes ww^T$ with $K_c$ the skew $3\times3$ matrix with entries $\pm c_i$; hence $\rk S_v\le2$ on $\widehat X_m$ (see~\cite[proof of Theorem~4.1]{Ott} and~\cite[Lemma~2.3]{CEO}).

\emph{A witness of rank $2R$.} For $m=2$ take $P=I_2$, $Q=\mathrm{diag}(1,-1)$, $W=\big(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\big)$; then $\det S_v=4$, so $\rk S_v=6$. For $m=1$ take $P=(1)$, $Q=W=(0)$; then $\rk S_v=2$. For general $m$ let the three slices be block diagonal with $\lfloor m/2\rfloor$ blocks of the $m=2$ witness and, if $m$ is odd, one $1\times1$ block of the $m=1$ witness. Reordering rows and columns makes $S_v$ the direct sum of the corresponding $S$-matrices, so $\rk S_v=6\lfloor m/2\rfloor+2(m-2\lfloor m/2\rfloor)$, which is $3m=2R$ for $m$ even and $3m-1=2R$ for $m$ odd. (For $m$ even, a witness is also given in~\cite[proof of Theorem~4.1(ii)]{Ott}.)

\emph{The equation.} By Lemma~\ref{lem:minors}(c), $S_v$ at the witness has a nonsingular principal submatrix of size $2R$; its Pfaffian $\Pf$ is a nonzero form of degree $R$. By Lemma~\ref{lem:minors}(b) with $\rho=2$, $\ord_{X_m}\Pf\ge(2R-2)/2=R-1$. On $\widehat\sigma_{R-1}$ the rank of $S_v$ is at most $2(R-1)$, so the principal $2R\times2R$ submatrix is singular there and $\Pf$ vanishes on $\sigma_{R-1}(X_m)$; in particular $\sigma_{R-1}(X_m)\ne\PP^{N-1}$.

\emph{The generic rank.} $X_m=\PP^2\times\PP^{m-1}$ has dimension $m+1$. By Abo and Brambilla~\cite[Corollary~1.4(ii)]{AB} (their $\PP^2\times\PP^n$ with $n=m-1$), $\sigma_s(X_m)$ has the expected dimension $\min\{s(m+2)-1,N-1\}$ unless $(m-1,s)=(2k+1,3k+2)$ with $k\ge1$, that is, unless $m\ge4$ is even and $s=3m/2-1$. For $s=R$ this exception does not occur, and $R(m+2)\ge N$ (multiplied by $2$: for $m$ odd, $(3m-1)(m+2)=3m^2+5m-2\ge3m^2+3m$; for $m$ even, $3m(m+2)\ge3m(m+1)$). So $\sigma_R(X_m)=\PP^{N-1}$, and with the previous paragraph the generic rank is $R$.

\emph{The formula.} Corollary~\ref{cor:genericbound}(b) gives $D(n)\le\lfloor(R-1)n/R\rfloor$, in particular $\ord_{X_m}\Pf\le R-1$, so $\ord_{X_m}\Pf=R-1$. Lemma~\ref{lem:deriv} with $G=\Pf$, $e=R$ gives $D(n)\ge\lfloor(R-1)n/R\rfloor$ for every $n$. Then $\alpha(m')=\min\{n:\lfloor(R-1)n/R\rfloor\ge m'\}=\lceil Rm'/(R-1)\rceil$ and $\ahat(X_m)=R/(R-1)$.
\end{proof}

For odd $m\ge3$, $\sigma_{R-1}(X_m)$ is not a hypersurface: by~\cite[Corollary~1.4(ii)]{AB} it has codimension $3m(m+1)/2-(R-1)(m+2)=3$. The Pfaffians of size $3m-1$ are still equations of degree $R$ of $\sigma_{R-1}(X_m)$, which is all the formula needs.

\appendix
\section{Data for the degree certificate}\label{app:data}

\emph{Ordering.} Monomials $\omega_{ij}$ of a space $S(a,b)$ are listed with $i$ increasing and, for fixed $i$, $j$ increasing; a vector $v\in V$ is listed as $(v_{00},v_{01},\dots,v_{06},v_{10},\dots,v_{36})$. A form $\psi_k$ is given by its coefficients in this order.

\emph{The relations.} The coefficients of $\psi_1,\dots,\psi_5$ for the two choices $\psi_A$ and $\psi_B$:
\begin{center}\small
\begin{tabular}{clll}
$k$ & bidegree & $\psi_{A,k}$ & $\psi_{B,k}$\\\hline
1 & $(2,1)$ & $(1,2,2,2,2,1)$ & $(2,-1,-1,-2,2,-2)$\\
2 & $(2,1)$ & $(1,1,-1,2,-1,2)$ & $(1,-2,-2,2,2,-1)$\\
3 & $(1,1)$ & $(2,2,-2,2)$ & $(-1,-1,1,-2)$\\
4 & $(3,0)$ & $(1,2,-1,-2)$ & $(1,-1,2,2)$\\
5 & $(2,1)$ & $(-1,2,1,-1,-1,1)$ & $(2,1,1,-2,-2,-2)$\\
\end{tabular}
\end{center}

\emph{The matrices.} The $62$ coordinates of $\bigoplus_kS(L-a_k)$ are ordered by $k$ and then by monomial; the $25\times62$ matrix $T$ of $t\mapsto\sum_k\psi_kt_k$ has rows indexed by the monomials of $S(4,4)$ in the same order. The basis of $K=\ker T$ is the one read off from the reduced row echelon form of $T$ over $\Q$: one vector for each non-pivot column, in increasing order, with entry $1$ in that column, the negated reduced-row-echelon entries in the pivot columns and $0$ elsewhere, then multiplied by the least common multiple of the denominators of its entries. Rows of $M$ are indexed by the pairs $(k,\omega)$ with $\omega$ a monomial of $S(a_k)$, ordered by $k$ and then by monomial, and $M(v)_{(k,\omega),t}=v(\omega\,t_k)$. Another integer basis of $K$ multiplies $\det M$ by a nonzero rational constant, which can only change (C2) at primes dividing its numerator or its denominator.

\emph{The lines} $v_0+tv_1$. Each vector is shown as the $4\times7$ array $(v_{ij})$, $i$ indexing rows and $j$ columns.
{\small
\noindent Line 1, $p=1000003$:
\[v_0=\begin{pmatrix}461 & 152 & 235 & 910 & -959 & -842 & 273 \\ -253 & 27 & 662 & -330 & 872 & 497 & 445 \\ -398 & 276 & -586 & 23 & 835 & -723 & 752 \\ -147 & -634 & -116 & -637 & -648 & 703 & 79\end{pmatrix},\]
\[v_1=\begin{pmatrix}-31 & -370 & -77 & 57 & -772 & -533 & -478 \\ 865 & -80 & -647 & -22 & 983 & 85 & 319 \\ 781 & 353 & 209 & 529 & 895 & 423 & 608 \\ -331 & -334 & 338 & 166 & 840 & 636 & 892\end{pmatrix}.\]
\noindent Line 2, $p=32003$:
\[v_0=\begin{pmatrix}-138 & -662 & -787 & 740 & 12 & 517 & -91 \\ -223 & -794 & 307 & 857 & 1 & 794 & -246 \\ -704 & -606 & 251 & 338 & -391 & -708 & 252 \\ 111 & -954 & 783 & -621 & 465 & 149 & 612\end{pmatrix},\]
\[v_1=\begin{pmatrix}907 & 463 & -722 & -735 & -10 & -673 & 659 \\ 759 & -28 & 810 & -917 & 10 & 832 & 151 \\ -309 & 204 & 960 & 305 & 853 & -691 & -16 \\ 638 & -854 & -193 & 349 & 901 & 498 & 819\end{pmatrix}.\]
\noindent Line 3, $p=32003$:
\[v_0=\begin{pmatrix}487 & 142 & -153 & -210 & -276 & 340 & -263 \\ -484 & 750 & -711 & 69 & -604 & -863 & 808 \\ -712 & -616 & 467 & -789 & 112 & 269 & -769 \\ 72 & 177 & -533 & -177 & 924 & -282 & 25\end{pmatrix},\]
\[v_1=\begin{pmatrix}-288 & 442 & 22 & 597 & 86 & -373 & -140 \\ -82 & -549 & -151 & -44 & -265 & 367 & 600 \\ 587 & 11 & -234 & 924 & 821 & -824 & -745 \\ 510 & 240 & -997 & -375 & 536 & -488 & 199\end{pmatrix}.\]
}
With the basis above, the leading coefficients $\det M_A(v_1)$ and $\det M_B(v_1)$ modulo $p$ are $511855$ and $687944$ on line~1, $1578$ and $26768$ on line~2, and $29341$ and $13683$ on line~3.

\section*{Status}

This is version 2 (December 2026) of a record on the preprint server Hexagon (hexagonmath.org), whose identifier is hexagon:2612.02865. Version 1, hexagon:2612.02865v1, was posted on 16 December 2026. Each version also has a copy on Zenodo; the copy of this version, with the programs, is 10.5281/zenodo.25311784. Version 2 adds the programs behind the computations and their outputs (Section~\ref{sec:comp}), the dimension count of Section~\ref{sec:flat}, and a proof by hand of $D(n)<\lfloor9n/10\rfloor$ for $122\le n\le279$, which version 1 checked by computer. The statements are unchanged. No machine-checked formal proof accompanies this version. Corrections are posted as new versions of this Hexagon record.

\section*{AI use}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models through Claude Code. Claude Sonnet 5.5 found the flattenings and wrote the proofs of Lemmas~\ref{lem:minors}--\ref{lem:joinfill} and~\ref{lem:gcd} and of Theorems~\ref{thm:main}--\ref{thm:fam}; Claude Opus 5.5 linked the problem to secant varieties, found $28$ and $25$ numerically, and drafted this text. Separate Claude agents re-derived every proof and recomputed the degree certificate independently. A further Claude agent refereed the note; its corrections were applied. OpenAI models, run through the Codex command-line tool, read the text before publication; each item they raised was checked at its line, and every confirmed one was repaired. A Google Gemini model read the PDF of version~1 as a referee; each point it raised was checked at its line, and none was an error in a statement or a proof. These agent checks are not peer review.

\end{document}